\documentclass[11pt,letterpaper]{article}

\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Non-ergodicity on relative character varieties of punctured surfaces}}
\setlist[enumerate,1]{label=(\arabic*),leftmargin=2.5em}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PSL}{\mathrm{PSL}(2,\R)}
\newcommand{\SL}{\mathrm{SL}(2,\R)}
\newcommand{\M}{\mathcal M}
\newcommand{\Mod}{\mathit{Mod}}
\newcommand{\T}{\mathcal T}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vv}{\boldsymbol v}
\newcommand{\ww}{\boldsymbol w}
\newcommand{\uu}{\boldsymbol u}
\newcommand{\ee}{\boldsymbol e}
\newcommand{\eps}{\epsilon}
\newcommand{\Id}{I}

\newcommand{\Teich}{\mathit{Teich}}
\newcommand{\HH}{\mathbb H^2}
\newcommand{\RP}{\mathbb R\mathrm P^1}
\allowdisplaybreaks[1]
\begin{document}
\begin{center}
\vspace*{1.3em}
{\LARGE\bfseries Counterexamples to the punctured-surface analogue of Goldman’s ergodicity conjecture\par}
\vspace{.6em}
{ Viraj Joshi, Inyoung Ryu, and Tian Yang \par}
\vspace{.5em}
\end{center}

\begin{abstract}
Let $\Sigma$ be a connected oriented surface with $p\geqslant 1$ punctures and $\chi(\Sigma)\leqslant-2$. We study the mapping class group action on the $2p$ connected components of the space of type-preserving $\PSL$-characters of $\pi_1(\Sigma)$ on which Ryu\,\cite{R} showed that almost every representation gives a negative answer to Bowditch's question\,\cite{B}. We prove that if $\Sigma$ is not the four-punctured sphere, then the action on each of these components is not ergodic. More precisely, each of these components contains infinitely many pairwise disjoint invariant measurable subsets of positive measure. This disproves the punctured-surface analogue of Goldman's ergodicity conjecture.
\end{abstract}

\section{Introduction}
Let $\Sigma=\Sigma_{g,p}$ be a connected oriented surface of genus $g$ with $p\geqslant1$ punctures and $\chi(\Sigma)\leqslant-2$. A representation $\rho\colon\pi_1(\Sigma)\to\PSL$ is \emph{type-preserving} if it sends the peripheral elements to parabolic elements. Let $\M_n^s(\Sigma)$ be the space of conjugacy classes of non-elementary type-preserving representations with relative Euler class $n$ and sign $s\in\{\pm1\}^p$. We let $p_\pm(s)$ denote the numbers of positive and negative signs, respectively. The mapping class group $\Mod(\Sigma)$ consists of the isotopy classes of orientation preserving self-diffeomorphisms fixing each puncture. We use the measure induced by the Goldman symplectic form\,\cite{G84,GHJW} (see also \cite[Section 1.4]{G06}).

For the four-puncture sphere, Yang\,\cite[Theorem 1.4]{Y} showed that the mapping class group action on each connected component with $|n|<-\chi(\Sigma)$ is ergodic. 

Recently, Ryu\,\cite[Theorem 1.3]{R} showed that on each of the $2p$ connected components\,\cite[Corollary 1.6 and Proposition 2.2]{RY} in the following theorem, the set $\Omega$ of conjugacy classes sending all the essential non-peripheral simple closed curves to hyperbolic elements has full measure. Thus almost every representation in each of these components gives a counterexample to a question of Bowditch\,\cite[Question C]{B}. In this paper we study the mapping class group action on these components.

\begin{theorem}\label{main}
Suppose $\Sigma\neq \Sigma_{0,4}$ and that one of the following holds.
\begin{enumerate}
\item $n=-\chi(\Sigma)-1$ and $p_-(s)=1$.
\item $n=\chi(\Sigma)+1$ and $p_+(s)=1$.
\end{enumerate}
Then $\M_n^s(\Sigma)$ contains infinitely many pairwise disjoint $\Mod(\Sigma)$-invariant measurable subsets of positive measure. In particular, the $\Mod(\Sigma)$-action on $\M_n^s(\Sigma)$ is not ergodic.
\end{theorem}

Goldman\,\cite[Conjecture 3.1]{G06} formulated his ergodicity conjecture for closed surfaces. To the best of our knowledge, Theorem~\ref{main} gives the first counterexamples to the punctured-surface analogue (formulated by Yang\,\cite[Conjecture 1.5]{Y}). 

For $g\geqslant2$ and
\[
 \chi(\Sigma)+p_+(s)<n<-\chi(\Sigma)-p_-(s),
\]
Joshi and Ryu \cite[Theorem 1.1]{JR} proved that the $\Mod(\Sigma)$-action is ergodic on the subset of $\M_n^s(\Sigma)$ consisting of conjugacy classes sending some essential non-peripheral simple closed curve to a non-hyperbolic element. In (1) and (2) of Theorem~\ref{main}, $n$ attains the upper and the lower bound in the generalized Milnor--Wood inequality \cite[Theorems 1.1 and 1.2(1)]{RY}, respectively. In both cases the above subset has measure zero by \cite[Theorem 1.3]{R}.

Let $(n,s)$ be as in Theorem~\ref{main} and let $q$ be the unique negative puncture in (1) or the unique positive puncture in (2). Let $S$ be the surface obtained by filling in $q$. Then $|n|=-\chi(S)$. Although $\rho$ does not descend to $\pi_1(S)$, we can use the filling to compare the lengths of arcs and closed curves on the two surfaces. We call a simple ideal arc or a simple closed curve on $\Sigma$ a \emph{lift} of one on $S$ if they are isotopic after filling in $q$.

When $p\geqslant2$, we decorate each $X\in\Teich(S)$ by horocycles of length $1$ and use the normalized $\lambda$-lengths as in Section 2.2.

\begin{theorem}\label{arcmain}
Suppose that $p\geqslant2$. There is a measurable map
\[
 \Omega\longrightarrow\Teich(S),\qquad [\rho]\longmapsto X_\rho,
\]
equivariant with respect to the forgetful homomorphism $\Mod(\Sigma)\to\Mod(S)$, such that for every simple essential ideal arc $e$ on $S$,
\[
 \lambda_{X_\rho}(e)=\inf_{e'}\lambda_\rho(e'),
\]
where $e'$ ranges over the lifts of $e$ to $\Sigma$. Moreover, there is a non-empty open subset $U$ of $\Teich(S)$ such that the inverse image of every non-empty open subset of $U$ has positive measure.
\end{theorem}

When $p=1$, $S$ is a closed surface of genus $g\geqslant2$. We also denote by $X$ the holonomy representation of $X\in\Teich(S)$.

\begin{theorem}\label{tracemain}
Suppose that $p=1$. For each $X\in\Teich(S)$ there exists $[\rho]\in\M_n^s(\Sigma)$ such that for every essential simple closed curve $\alpha$ on $S$,
\[
 \inf_{\beta}|\tr\rho(\beta)|=|\tr X(\alpha)|,
\]
where $\beta$ ranges over the lifts of $\alpha$ to $\Sigma$. Moreover, as $X$ varies over any non-empty open subset of $\Teich(S)$, the set of such $[\rho]$ has non-empty interior in $\M_n^s(\Sigma)$.
\end{theorem}

We obtain the second assertion of Theorem~\ref{main} by taking the image of $X_\rho$ in the moduli space of $S$ in Theorem~\ref{arcmain} and taking the infimum over $\alpha$ in Theorem~\ref{tracemain}.

Conjugation by an orientation reversing isometry of $\HH$ interchanges (1) and (2) of Theorem \ref{main} and commutes with the mapping class group action. It preserves the measure class, the normalized $\lambda$-lengths and the absolute traces. Hence it suffices to consider (1). We prove Theorem~\ref{arcmain} in Section~\ref{punctured} and Theorem~\ref{tracemain} in Sections~\ref{closed} and~\ref{closedend}.

\section{Preliminary}
\subsection{The relative Euler classes and the signs}

We use the conventions of \cite[Sections 2.1 and 2.3]{RY}. Choose the peripheral elements to be positively oriented about the punctures. Orient each boundary circle as a peripheral element of the corresponding end, with the surface on its right. Allowing also hyperbolic boundary holonomies, there is a preferred lift of each boundary holonomy to the universal covering group of $\PSL$ fixing a point on the universal cover of $\RP$. It projects to the positive trace lift in $\SL$. The product of the commutators of the handle generators followed by the preferred boundary lifts is $z^{e(\rho)}$, where $z$ is the central generator given by the path
\[
 \begin{pmatrix}\cos t&\sin t\\-\sin t&\cos t\end{pmatrix},
 \qquad 0\leqslant t\leqslant\pi .
\]
Thus its image in $\SL$ is $(-1)^{e(\rho)}\Id$.

For $[\rho]\in\Omega$ cut along any non-empty collection of disjoint, pairwise non-isotopic essential non-peripheral simple closed curves. The relative Euler classes of the restrictions add up to $e(\rho)$\,\cite[Proposition 3.7]{G88}. Indeed, for a separating cut the boundary lifts cancel, and for a non-separating cut their product becomes a commutator upon gluing, by uniqueness of the preferred lifts. Each piece $Y$ has at least one boundary circle coming from the cut, whose holonomy is hyperbolic. Hence by \cite[Theorem 1.8]{RY} we have
\begin{equation}\label{piece}
 e(\rho|_{\pi_1(Y)})\leqslant-\chi(Y)-p_-(Y),
\end{equation}
where $p_-(Y)$ is $1$ if $q$ belongs to $Y$ and $0$ otherwise. Since the upper bounds add up to $n$, equality holds on every piece. Thus a pair of pants containing $q$ has relative Euler class $0$, and any other pair of pants has relative Euler class $1$ (cf.~\cite[Section 3.3, proof of Corollary 3.9]{R}).

\subsection{The signs of ideal triangles}

For $\vv\in\R^2\setminus\{0\}$ let $P_{\vv}\uu=\uu+\det(\vv,\uu)\vv$. The trace two lift of a positive or negative parabolic element is respectively $P_{\vv}$ or $P_{\vv}^{-1}$, with $\vv$ unique up to sign. At each lift of a puncture take this vector for the corresponding peripheral element. This assignment is equivariant since $AP_{\vv}A^{-1}=P_{A\vv}$ for $A\in\SL$. Its line gives the developed ideal vertex. The normalized $\lambda$-length of an ideal arc with endpoint vectors $\vv,\ww$ is $|\det(\vv,\ww)|$.

For an ideal triangulation with distinct developed vertices in every triangle, the sign $\eps(T)$ of a triangle $T$ is $+1$ if the cyclic order is preserved and $-1$ otherwise. We recall two formulas from the lengths coordinates. First, by \cite[Equation (2-1)]{Y},
\[
 2e(\rho)=\sum_T\eps(T).
\]
Second, the signed contribution at a corner with opposite side of length $a$ and adjacent sides of lengths $b,c$ is $\eps(T)\frac{a}{bc}$\,\cite[Proposition 3]{K}. These contributions sum to the sign of the puncture for the normalized decoration. Indeed, taking the vector at the corner to be $(1,0)^{\mathsf T}$, the contribution is the signed difference between the real coordinates of the two other vertices in peripheral order. Conversely, positive lengths and triangle signs with non-zero corner sums determine a decorated representation (see \cite[Proposition 3]{K}, \cite[Proposition 3.2]{Y}). Develop successively across the lifted triangles, whose dual graph is a tree. If the sum at a puncture is $t$, multiplying all its vectors by $\sqrt{|t|}$ normalizes that puncture.

We need the signed triangle count also on a piece $Y$ with hyperbolic boundary circles and the puncture $q$. Place one mark on each boundary circle. For the positive trace holonomy $A$ of a preferred boundary element choose as developed mark a point of the \emph{exterior interval}, the interval on which $A$ moves points backwards in the positive cyclic order. For $A=\operatorname{diag}(t,t^{-1})$ with $t>1$, this is $(-\infty,0)$. Extend the choice equivariantly.

\begin{lemma}\label{caps}
Suppose $e(\rho|_{\pi_1(Y)})=-\chi(Y)-1$. In any triangulation with these marks and $q$ as vertices and with distinct developed vertices in every triangle, exactly one triangle is negative.
\end{lemma}
\begin{proof}
Glue to each boundary a hyperbolic pair of pants with two positive cusps and the prescribed geodesic boundary length. We can arrange that one cusp has the assigned developed point. Indeed, the preferred boundary element of the attached pair of pants has holonomy $A^{-1}$. Since the pair of pants has relative Euler class $1$, the two positive peripheral lifts have product $-A$ for compatible paths to the base point. If the first is $P_{\vv}$, $\vv=(x,y)^{\mathsf T}$, then
\[
 -2=\tr(P_{\vv}^{-1}A)=t+t^{-1}+(t-t^{-1})xy .
\]
Thus its fixed point is in the exterior interval, on which the diagonal centralizer acts transitively. Topologically, extend the mark to this cusp along a simple arc in the attached pants. The old boundary side becomes a loop based at this cusp enclosing the other cusp. Adding the radius of this once-punctured monogon gives one extra triangle. This is the usual description obtained by cutting the pants along the arc from the boundary to the first cusp. The three developed vertices of this triangle are distinct since the attached pair of pants is hyperbolic. The triangle is positive by the corner sum at the second cusp, which is incident to just one corner. If there are $m$ boundary circles, the Euler characteristic drops by $m$ and the relative Euler class increases by $m$. The signed triangle formula on the resulting punctured surface gives exactly one negative triangle, necessarily on the original side.
\end{proof}

\subsection{Moving a puncture}

Suppose a triangulation is given after filling in $q$. Fix a lift of the initial position of $q$ in the universal cover of the filled surface. For each lifted triangle, move $q$ along the projection of a path to its interior by an ambient isotopy and pull the triangulation back by the terminal diffeomorphism. We call the resulting system of arcs a \emph{lift of the triangulation} to the punctured surface. The isotopy class depends only on the triangle of the universal cover. Indeed, two such paths are homotopic with the endpoint allowed to move in the triangle, and isotopy extension for the moving point gives the same class\,\cite[Theorems A and B]{Pal}. This describes every system isotopic to the given one after filling in $q$, by tracking the point under such an isotopy.

Join $q$ to the three corners of its triangle. Crossing an interior side $AB$ changes the arc $AB$ to the other arc about $q$, keeping the two arcs $qA,qB$. To see this, move $q$ transversely through an interior point of $AB$. At the crossing the two arcs become the two subarcs of $AB$. This description applies to a specified occurrence of a side even when sides are identified.

Suppose that for every position of $q$ the triangulation so obtained is admissible and has just one negative triangle. Conjugate the negative peripheral holonomy at $q$ to $u\mapsto u-1$. Denote the three developed neighbors in order by $u_A,u_B,u_C$, followed by $u_A-1$. The three successive differences sum to $-1$ and have the signs of the incident triangles. Thus the negative triangle is incident to $q$. The new sector after crossing $AB$ has signed difference
\begin{equation}\label{sector}
 u_A-1-u_B=-1-(u_B-u_A).
\end{equation}
If $u_B-u_A$ is negative, the other two differences are positive, so the new sector is positive. If it is positive the new sector is negative. Thus we can orient the dual graph in the universal cover by crossing the side opposite $q$ in the negative triangle. Every interior adjacency has exactly one direction. Each vertex has one outgoing edge unless that side is on the boundary, in which case it has none. On a connected graph with this property, any two forward paths agree after deleting finite initial segments, since this holds at adjacent vertices. In particular there is at most one vertex with no outgoing edge.

\section{Filling in the negative puncture when \texorpdfstring{$p\geqslant2$}{p >= 2}}\label{punctured}

\subsection{The infima of the lengths}

Fix $[\rho]\in\Omega$. For each simple essential ideal arc $e$ of $S$, let
\[
 L(e)=\inf\{\lambda_\rho(e')\mid e'\text{ is a simple ideal arc on }\Sigma
               \text{ isotopic to }e\text{ after filling in }q\}.
\]
We first check admissibility. An arc from $q$ to a positive puncture is admissible since the product of their peripheral elements based along the arc is hyperbolic. For an arc joining two distinct positive punctures the same argument applies, and the product of the positive lifts has trace $2-\lambda_\rho(e')^2$. Thus $\lambda_\rho(e')>2$. Here the boundary of a neighborhood of the two punctures and the arc is essential and non-peripheral since $\chi(\Sigma)\leqslant-2$.

For a returning arc $e'$ at a positive puncture take a regular neighborhood of the puncture and the arc. Neither of the two other boundary curves of this pair of pants bounds a disk or a disk containing only $q$, since $e$ is essential. Either may enclose a positive puncture. Absorb the corresponding punctured disks into the pair of pants. Its relative Euler class is $1$ by \eqref{piece}. In fact the two remaining curves cannot be parallel in $\Sigma$ unless the complement is an annulus, which is impossible here since it contains $q$. Let the positive trace lifts of the boundary elements be $P_{\vv},U,V$, with $P_{\vv}UV=-\Id$. Since the returning arc goes around one of the other boundaries, we have
\[
 \lambda_\rho(e')=|\det(\vv,U\vv)|=|\tr(P_{\vv}U)-\tr U|
                  =\tr U+\tr V\geqslant4 .
\]

\begin{proposition}\label{inf}
For any ideal triangulation $\T$ of $S$, the numbers $L(e)$, $e\in\T$, are simultaneously approached by the lengths of the edges of lifts of $\T$. With all triangle signs positive their corner sums on $S$ are $1$ at every puncture.
\end{proposition}
\begin{proof}
The triangulations obtained by joining $q$ to the three vertices of its triangle have exactly one negative triangle by the signed triangle formula. Follow the directed path of Section 2.3. Write $a,b,c$ for the lengths of $BC,CA,AB$ and $x,y,z$ for those of $qA,qB,qC$, choosing the names so that $qAB$ is negative. The sum at $q$ and \eqref{sector} give
\begin{equation}\label{change}
 -\frac{c}{xy}+\frac{a}{yz}+\frac{b}{zx}=-1,\qquad
 c'=c-xy=\frac{ax+by}{z}.
\end{equation}
The label of the crossed side changes length from $c$ to $c'$. The other labels are unchanged. For a repeated side the two occurrences represent a single label and it is counted once. In particular the sum over labels strictly decreases. There is no boundary and the path is infinite.

Each labeled length decreases weakly and is bounded below by $2$. Its limit is independent of the initial lift by agreement of the forward paths. Every $e'$ in the definition of $L(e)$ occurs in some lift, since after filling in $q$ one can complete $e'$ to the given triangulation by an isotopy, keeping the other edges off $q$. The common limit is therefore at most every $\lambda_\rho(e')$ and at least $L(e)$. This proves simultaneous convergence.

Let $G$ be the sum of the unsigned corner contributions on $\T$ for the current lengths. The contributions at the three corners $A,B,C$ from inside the punctured triangle are respectively
\begin{equation}\label{cor}
 \frac{a}{bc'}+\frac{y^2}{cc'},\qquad
 \frac{b}{ac'}+\frac{x^2}{cc'},\qquad
 \frac{c'}{ab}.
\end{equation}
For instance the first one is $\frac{z}{bx}-\frac{y}{cx}$, and the formulas follow from \eqref{change}. Here we are computing the contributions before the move, using $c'=c-xy$ only to simplify the expressions. In particular, even if $BC$ or $CA$ is identified with $AB$, the letters $a,b$ in \eqref{cor} retain their old values. Since $xy=c-c'$ is the decrease of a convergent sum, it tends to zero. The lengths of the labeled edges are bounded above and bounded away from zero. Comparing \eqref{cor} with the unsigned contributions of the original triangle gives
\[
 \frac{x^2+y^2}{cc'}=p-1-G+o(1).
\]
In particular the left hand side has a limit. If it were positive, $\min\{x,y\}$ would tend to zero and $\max\{x,y\}$ would be bounded away from zero. So would $z$ by \eqref{change}. From some step on exactly one of the three arcs from $q$ would have length below a fixed small constant, and it would be one of the two arcs kept at the next step. This same arc of positive length would then be kept forever, a contradiction. Thus $x,y,z$ tend to zero. Applying \eqref{cor} at each puncture separately proves the second assertion, including when several of the corners coincide.
\end{proof}

\subsection{The change under a diagonal switch}

\begin{proposition}\label{pt}
For a diagonal switch in an ideal quadrilateral $ABCD$ on $S$, we have
\[
 L(AC)L(BD)=L(AB)L(CD)+L(BC)L(DA).
\]
\end{proposition}
\begin{proof}
Erase the diagonal. In the universal cover the dual graph of this coarser decomposition is obtained from either of the two dual graphs by contracting the edges corresponding to the diagonal. Each such edge joins the two triangles of one quadrilateral. A side which is the radius of a folded triangle is not switched. All other identifications of sides are allowed.

The orientations on the surviving edges are the same. Indeed, moving $q$ across a surviving side changes its length by the same amount in either refinement, since the two pulled back systems agree on every common side. At a contracted pair of vertices one of the two outgoing arrows is internal, leaving exactly one outgoing arrow. Since a triangle contains at most one occurrence of the switched diagonal, no two contracted edges have a common vertex. Hence the forward paths in the two refinements, started over the same coarse vertex, project to the same infinite path after repetitions are omitted.

Above each vertex of this path choose in each refinement a triangle visited by its forward path. By Section 2.3 we may use the same path to the interior of the lifted coarse cell and then move the point into the chosen triangles by isotopies supported in the interior of the cell. Thus the common sides are fixed and both diagonals can be compared in the same cut-open quadrilateral, even when sides are identified. All their labeled lengths tend to the corresponding infima by Proposition~\ref{inf}.

When $q$ is outside the quadrilateral the two positive triangles give the usual Ptolemy relation by the determinant identity (see \cite[Proposition 2.6(a)]{P}, \cite[Proposition 2.3(1)]{Y}). Suppose $q$ is inside, say in $ABC$ for the first refinement. Work in the abstract cut-open quadrilateral. Normalize at $q$ as in \eqref{sector}. In the fan around $q$ the successive vertices are
\[
 B_0,\ C,\ A,\ B_1,\qquad u_{B_1}=u_{B_0}-1 .
\]
Exactly one of the three differences is negative. Hence both triples $B_i,C,A$, $i=0,1$, have positive cyclic order. Indeed the possible orders on the real line are
\[
 C<A<B_1<B_0,\qquad A<B_1<B_0<C,\qquad B_1<B_0<C<A,
\]
where the letters denote their real coordinates. The developed triangle $ACD$ across $AC$ is positive. Thus for both $i$ the four vertices $A,B_i,C,D$ are in positive cyclic order.

The two isotopy classes of diagonals from $B$ to $D$ are distinguished by the side containing $q$. Both have representatives disjoint from $qB$ in their interiors. Cutting along $qB$, they run respectively from $B_0$ and $B_1$ to $D$ in this development. Up to sign the two vectors at $B_0,B_1$ differ by a vector of length $\lambda_\rho(qB)$ in the first coordinate direction. Thus their two lengths to $A$ differ by at most $\lambda_\rho(qA)\lambda_\rho(qB)$ and their two lengths to $C$ by at most $\lambda_\rho(qC)\lambda_\rho(qB)$. One length in each pair is the original side length. Both errors tend to zero by the proof of Proposition~\ref{inf}. Applying Ptolemy with the choice of $B_i$ given by the second path and passing to the limit proves the assertion.
\end{proof}

Applying \cite[Theorem 3.1]{P} to the lengths $\sqrt{2}\,L(e)$ in Penner's convention gives a complete marked hyperbolic surface $X_\rho$ on $S$. By Proposition~\ref{inf} and Section 2.2, each decorating horocycle has length $1$ (see also \cite[Lemma 4.4 and Theorem 5.2]{PL}). Indeed the positive ideal triangles develop to the usual hyperbolic structure, and the corner sums give completeness at the punctures. If $S=\Sigma_{0,3}$, its Teichm\"uller space is a point. Otherwise any two ideal triangulations of $S$ are related by a finite sequence of diagonal switches (see \cite[Proposition 7.1]{P}, \cite[p.~1221]{Y}). Hence by Proposition~\ref{pt} the structure is independent of the triangulation. Since each simple essential ideal arc $e$ belongs to an ideal triangulation, we have $\lambda_{X_\rho}(e)=L(e)$ for every such $e$. In particular the assignment is equivariant under the forgetful homomorphism $\Mod(\Sigma)\to\Mod(S)$. It is measurable because each length is a countable infimum of continuous functions.

\subsection{The image in Teichm\"uller space}

We show that every neighborhood of each point in a non-empty open subset of $\Teich(S)$ has inverse image of positive measure. Fix $\T$. Let $d_i$ be the number of corners at puncture $v_i$, counted with multiplicity. Give each edge from $v_i$ to $v_j$ length $\sqrt{d_i d_j}$. Each corner at $v_i$ contributes $\frac1{d_i}$. Write $\lambda$ for the tuple of these lengths. For arbitrary positive lengths $b$ let
\[
 G_d(b)=\sum_i d_i\sum_{\text{corners at }v_i}
                \frac{b_{\rm opposite}}{b_{\rm adjacent,1} b_{\rm adjacent,2}} .
\]
As a function of the logarithms of the lengths this is a sum of exponentials of linear functions and is convex. At $\lambda$ each weighted corner contributes $1$. Each edge occurrence is opposite to one corner and adjacent to two, so the derivative with respect to each log length is $-2$. All these derivatives remain negative in a neighborhood. Consequently for normalized lengths $b$ in this neighborhood,
\begin{equation}\label{convex}
 0<b'\leqslant b,\qquad G_d(b')=G_d(b)\quad\Longrightarrow\quad b'=b
\end{equation}
by the supporting hyperplane inequality. Inequalities between tuples are coordinatewise.

Fix such a $b$ and insert $q$ into a face of $\T$. Keep all the old lengths, assign the sign $-1$ to $qAB$ and $+1$ to the other triangles. Choose $x,y>0$ tending to zero and $z$ by \eqref{change}, using the three side lengths of this face. The sum at $q$ is $-1$ and, by \eqref{cor}, each other sum tends to $1$. Normalizing gives representations in the required component with old edge lengths tending to $b$. They are non-elementary since two parabolics have distinct fixed points.

For any sequence in $\Omega$ whose lengths on this fixed lift tend to $b$, the tuples of infima are bounded below by $2$ and above by the respective lifted lengths. Every subsequential limit $b'$ satisfies \eqref{convex} since its corner sums are $1$. Thus the tuples converge to $b$. It follows that for every neighborhood of the corresponding hyperbolic structure, sufficiently close lifted lengths on $\Omega$ force $X_\rho$ into that neighborhood. The strict closeness condition holds on a non-empty open set by the construction, and intersecting with $\Omega$ preserves positive measure\,\cite[Theorem 1.3]{R}.

This proves Theorem~\ref{arcmain}. Suppose that $S\ne\Sigma_{0,3}$. Since $\Teich(S)$ has positive dimension and $\Mod(S)$ acts properly discontinuously, the quotient is Hausdorff and has no isolated points. The image of $U$ in the quotient is open. It therefore contains infinitely many pairwise disjoint non-empty open sets. Indeed, choose two disjoint non-empty open subsets, keep the first and repeat the construction in the second. The inverse image of each of the resulting sets in $\Teich(S)$ meets $U$ in a non-empty open set. Hence by Theorem~\ref{arcmain} their inverse images under $[\rho]\mapsto[X_\rho]$ have positive measure. They are pairwise disjoint and $\Mod(\Sigma)$-invariant. This proves Theorem~\ref{main} for $p\geqslant2$.

\section{Simple closed curves when \texorpdfstring{$p=1$}{p = 1}}\label{closed}

In this case $S$ is closed of genus $g\geqslant2$. All simple closed curves considered below are essential and non-peripheral. Every such curve on $\Sigma$ remains essential on $S$. We will use the invariant function
\[
 I([\rho])=\inf_{\beta}|\tr\rho(\beta)|,
\]
where $\beta$ ranges over the simple closed curves on $\Sigma$. The absolute trace means the absolute value of the trace of either lift to $\SL$. Our purpose is to bound $I$ away from $2$ on an open set.

\subsection{The lifts of a simple closed curve}

Fix a marked hyperbolic structure on $S$. For the geodesic representative of a simple closed curve $\alpha$ on $S$, the full inverse image in $\HH$ cuts $\HH$ into regions. Their dual graph is a tree since each lifted geodesic separates. Fix a lift $o$ of the filled point. As in Section 2.3, a region $D$ determines an isotopy class $\alpha_D$ on $\Sigma$ by moving the point from $o$ into $D$ and pulling $\alpha$ back (see \cite[Theorem 7.1]{KLS}). One can start on a geodesic, since only the final position needs to avoid it. Every lift of $\alpha$ to $\Sigma$ occurs in this way by isotopy extension\,\cite[Section 5]{Pal}. Put
\[
 t(D)=|\tr\rho(\alpha_D)|.
\]

The edges at $D$ correspond to the boundary lines of the covering of the cut component containing the moving point. More explicitly, cut $S$ along $\alpha$, using the position of the point in $D$, and let $Y$ be the component containing it. Paths from the point to a boundary circle, with the endpoint free on that circle, correspond up to homotopy to its boundary lifts in the universal cover of $Y$. Here homotopies are taken in $Y$ with the point filled in. Each such path class is represented by a simple arc. Indeed choose one simple arc to the circle. All the path classes are obtained by prepending loops at the point, and pushing the point along such a loop and pulling the simple arc back realizes the required class. We call such an arc a seam.

Moving the point across the circle along a seam replaces the original curve by the third boundary of a regular neighborhood of the seam, the circle and $q$. This follows by pushing the circle to the other side of $q$ in that neighborhood. These two curves bound a pair of pants with $q$. They are disjoint, essential and non-isotopic on $\Sigma$, since the region between them contains $q$ and $g\geqslant2$. These descriptions also apply when the two boundary circles of $Y$ are copies of the same curve.

\begin{lemma}\label{decrease}
For $[\rho]\in\Omega$, at most one neighbor of any region $D$ has strictly smaller $t$.
\end{lemma}
\begin{proof}
Work in the punctured component $Y\setminus\{q\}$, with the representation transported by the chosen motion into $D$. Along a seam choose the positive trace boundary holonomy $A$ and the trace two peripheral holonomy $Q$ at $q$ in the same frame. By \eqref{piece} the intervening pair of pants has Euler class zero. Hence $QA$ is conjugate to the inverse of the positive trace lift of the third boundary. Write
\[
 A=\operatorname{diag}(a,a^{-1}),\qquad a>1,\qquad
 Q=P_{\vv}^{-1},\quad \vv=(x,y)^{\mathsf T}.
\]
Then
\begin{equation}\label{test}
 \tr(QA)-\tr A=-\det(\vv,A\vv)=(a-a^{-1})xy .
\end{equation}
The first equality follows from the definition of $P_{\vv}$ and holds in any frame. Thus the trace decreases exactly when the developed point of $q$ belongs to the exterior interval of this boundary lift.

Put one mark on each boundary circle of $Y$ and triangulate $Y$ with these vertices. For this triangulation we use the universal cover of $Y$, identified with the closure of $D$. The developed points, on the other hand, are determined by the representation of $\pi_1(Y\setminus\{q\})$ along the indicated paths. We choose the developed marks in their exterior intervals so that all the triangulations obtained by moving $q$ as in Section 2.3 are admissible. Here are the details of this generic choice. There are countably many conditions. An edge between different marks excludes the graph of a projective transformation, and a spoke from $q$ excludes a point. For an edge returning to a mark the two endpoint values differ by a non-identity transformation. Indeed its based loop, pushed slightly off the boundary, is simple and non-trivial after filling, since an edge cutting off an unmarked disk is excluded. The boundary segments themselves represent the boundary curves. The inclusion of the cut component into $S$ is injective on fundamental groups, so these curves stay essential on $S$, and their holonomies on $\Sigma$ are hyperbolic by the definition of $\Omega$. Each returning edge therefore excludes at most two values. We can also exclude coincidence of $q$ with any translate of a boundary mark along any seam.

By \eqref{piece} and Lemma~\ref{caps}, each triangulation obtained by joining $q$ to the three corners of its triangle has exactly one negative triangle. Hence by Section 2.3 the directed dual graph in the universal cover of $Y$ has at most one vertex with no outgoing edge. We show that each boundary line of $D$ across which $t$ decreases gives such a vertex.

Choose a seam ending in the interior of a segment of this boundary line. Move $q$ along it, stopping just inside the adjacent triangle. Transport the representation and the developed marks by the inverse motion and still denote the moving point by $q$. The remaining short arc gives the same crossing. Take the frame of \eqref{test} along this arc. Since $t$ decreases, $x/y<0$.

Take coordinates $(\theta,u)$ on a collar $(\R/\Z)\times[0,1]$ with the boundary circle at $u=0$, $\theta$ increasing in the preferred boundary orientation and $q=(0,u_0)$. We can take the short arc to be radial and the two spokes to the ends of the segment to lie, except at $q$, in $0\leqslant u<u_0$. Lift the strip $\R\times[0,u_0)$ to the universal cover of $Y\setminus\{q\}$ using the short arc. The two spokes start at the same lift of $q$ approached at $(0,u_0)$. Since translation by $1$ in $\theta$ acts on the developed marks by $A$, the two ends of the segment develop to $b$ and $Ab=a^2b$ for some $b<0$.

For $k\in\Z$, move $q$ around the circle $k$ times by the isotopy
\[
 (\theta,u)\longmapsto(\theta+sk\psi(u),u),\qquad 0\leqslant s\leqslant1,
\]
where $\psi$ is supported in $(0,1)$ and equals $1$ near $u_0$. In the cover of $Y$ the point moves from $(0,u_0)$ to $(k,u_0)$, in the triangle adjacent to the $k$-th translate of the segment on the same boundary line. The inverse terminal map on the collar lifts to $(\theta,u)\mapsto(\theta+k(1-\psi(u)),u)$ fixing $(0,u_0)$. Thus the two pulled back spokes end at marks translated by the same $k$, with developed points $a^{2k}b$ and $a^{2k+2}b$.

The intervals
\[
 (a^{2k+2}b,a^{2k}b),\qquad k\in\Z,
\]
partition the exterior interval except for the marks. By our choice of the marks, $x/y$ belongs to one of these intervals. The orientation of the side induced by the triangle is opposite to the preferred boundary orientation, so it runs from $a^{2k+2}b$ to $a^{2k}b$. Since $x/y$ lies strictly between them, the subtriangle with that boundary side is negative. Hence the lifted triangle of $Y$ has no outgoing edge. Its unique negative subtriangle specifies a single lifted boundary segment and therefore a single boundary line of $D$. Two distinct decreasing neighbors would thus give two distinct vertices with no outgoing edge, a contradiction.
\end{proof}

\subsection{A neighborhood of a closed Fuchsian representation}\label{local}

Fix a marked Fuchsian representation $X_*$ of $S$ with positive Euler class, viewed as a representation of $\pi_1(\Sigma)$ with trivial peripheral holonomy. We describe a neighborhood allowing that holonomy to vary. Fix a base point $*$ in $\Sigma$ and a path $c$ from $*$ to $q$ on $S$, using its truncation to base the peripheral element. For $h\in\pi_1(S,q)$ we write $X(h)$ for the value of the closed representation on $chc^{-1}$. We multiply paths in the order in which they are traversed and let deck transformations act on the left.

There are real analytic coordinates $(X,Q)$ on a local slice for conjugation, where $Q$ is the actual peripheral matrix near $\Id$ and $X$ ranges in a coordinate ball of marked closed Fuchsian representations. Indeed the group of $\Sigma$ is free on the handle generators, and the peripheral word is the inverse product of commutators. Its differential is onto at $X_*$ by varying a non-commuting handle pair \cite[Lemma 2.9]{RY}. Infinitesimal conjugations are in its kernel there. A slice is obtained by normalizing three distinct fixed points of two hyperbolic elements. Since the tangent space of the slice is complementary to the infinitesimal conjugations, the differential on the slice is still onto. The real analytic submersion theorem gives the assertion, with the fiber $Q=\Id$ identified locally with the closed Teichm\"uller space. We use $X$ both for the coordinates and the corresponding normalized closed representation.

Restrict to $Q=P_{\vv}^{-1}$, with $\vv$ small and taken up to sign. For $\vv\ne0$ this is an open chart in the component in (1). Indeed the preferred lift of $P_{\vv}^{-1}$ tends to the identity, so the Euler class is that of $X_*$. The centralizer is trivial and the image remains non-elementary. We include $\vv=0$ as a limiting value.

Represent $h\in\pi_1(S,q)$ by a loop avoiding $*$ and let $H_t$ be an ambient isotopy moving $q$ along this loop and fixing $*$. Define $\Phi_h([\rho])=[\rho\circ(H_1^{-1})_*]$. By isotopy extension the resulting mapping class depends only on $h$, and a change of base path only causes an inner automorphism (see \cite{Bir}, \cite[Section 2.1]{KLS}). If a path follows $g$ and then $h$, then $\Phi_{gh}=\Phi_h\circ\Phi_g$, with deck transformations acting on the left. In the local coordinates we have
\begin{equation}\label{action}
 \Phi_h(X,\vv)=\big(X+D_h(X,\vv),M_h(X,\vv)\vv\big),\qquad
 D_h(X,\vv)=O(|\vv|^2),\qquad M_h(X,0)=X(h)^{-1}
\end{equation}
with the last equality up to sign in $\SL$. Indeed, on $S$ the homotopy $H_t H_1^{-1}$ gives $H_1^{-1}(c)h\simeq c$ relative to the endpoints. Thus the inverse motion sends the based peripheral word to its conjugate by a word projecting to $ch^{-1}c^{-1}$ on $S$. Changing the joining arc around $q$ only introduces a peripheral power in the conjugator. Since the isotopy fixes $*$, the induced automorphism on $\pi_1(S,*)$ is the identity. The conjugation putting the result back in the slice therefore tends to the identity. The matrix $M_h$ is the product of that conjugation and the value of the conjugating word. Both $D_h$ and $M_h$ depend smoothly on $X$ and $Q$, hence are even in $\vv$. All estimates, including their differentiated versions, are uniform for a finite set of $h$ on a smaller coordinate ball.

\begin{lemma}\label{path}
In this chart let $D_0,\ldots,D_{k+1}$ be a simple path in the tree of $\alpha$. If $t(D_k)>t(D_{k+1})$, then $t(D_0)\geqslant t(D_k)$.
\end{lemma}
\begin{proof}
First take a representation in $\Omega$ with no equal consecutive values on this path. A strict increase followed by a strict decrease is impossible by Lemma~\ref{decrease}. The assertion follows by going backwards from the last edge.

For each fixed edge the squared traces are real analytic in the connected coordinate neighborhood, working with $\vv$ before identifying $\vv$ and $-\vv$. To see that they are not identically equal, fix $X$ and let $\vv$ tend to zero. The old and new curves agree up to isotopy after filling. Thus at $\vv=0$ the old boundary lift of positive trace and its product with the peripheral lift have the same positive trace. This sign persists near zero.

In a diagonalizing frame of the old boundary along the seam, let $a>1$ be its larger eigenvalue at zero. The corresponding eigenvalue at $\vv$ is $a+O(|\vv|^2)$ and the transported peripheral vector is $B\vv+O(|\vv|^3)$ for an invertible matrix $B$, since the conjugation along the seam and the change of frame are smooth in $Q$. By \eqref{test} the new squared trace minus the old one is
\[
 2(a+a^{-1})(a-a^{-1})(B\vv)_1(B\vv)_2+O(|\vv|^4).
\]
The quadratic term is not identically zero. The finitely many equalities on the path therefore exclude a closed set with empty interior. The complement meets $\Omega$ densely since $\Omega$ has full measure\,\cite[Theorem 1.3]{R}, \cite[Theorem A.1]{JR}. The strict last inequality persists under approximation and the desired weak inequality passes to the limit.
\end{proof}

\section{Filling in the only puncture}\label{closedend}
\subsection{Point pushing along a geodesic ray}

We construct an open set by prescribing the closed representation approached by a sequence of point pushes. The control of the transverse direction is needed to compare traces.

Take $X$ in a compact coordinate ball about $X_*$ contained in the chart of Section~\ref{local}. Identify the universal cover for $X$ with $\HH$ and put $o=i$. We choose the lift of $q$ at the end of the lifted base path $c$ to have image $o$. To do this, move the point by an ambient isotopy along the projection of a path from its initial lift to $o$. The lift of the isotopy starting at the identity commutes with all deck transformations. Composing the marking with it therefore leaves the normalized representation $X$ unchanged. For a direction $\xi\in\RP=\partial\HH$ let $k$ be the rotation about $o$ taking $\infty$ to $\xi$. Write
\[
 a_t=\operatorname{diag}(e^{t/2},e^{-t/2}),\qquad
 b=e^{-1/2},\qquad \ee_1=(1,0)^{\mathsf T}.
\]
Choose $\gamma_0=1$ and $\gamma_j\in\pi_1(S,q)$ so that $X(\gamma_j)o$ is within distance $R$ of $ka_j o$ for $j\geqslant1$. Take $R$ larger than the diameters of the closed surfaces in the ball. Put
\begin{equation}\label{frame}
 K_j=X(\gamma_j)^{-1}ka_j,\qquad h_j=\gamma_j^{-1}\gamma_{j+1}.
\end{equation}
The frames $K_j$ lie in a compact set and the $h_j$ in a finite set, uniformly in the ball. For the latter assertion, the displacements of $o$ are bounded by $2R+1$. To see the uniformity, take a finite geodesic triangulation for $X_*$ with $q$ as a vertex. For nearby $X$ keep one representative of each vertex orbit fixed in $\HH$, in particular $o$, and move the other vertices equivariantly. Extending over the triangles gives uniformly bilipschitz equivariant homeomorphisms fixing $o$. Indeed we may interpolate by barycentric coordinates in the hyperboloid model, normalizing each non-zero non-negative linear combination of the three vertex vectors to have Lorentz norm squared $-1$. These maps agree on the sides and are close to the identity on a finite set of representative triangles. For $X$ sufficiently close they preserve the cyclic order in every vertex star, giving local homeomorphisms. On the compact quotients the resulting covering induces an isomorphism on fundamental groups, so it has degree one. Thus a bound on $d(o,X(h)o)$ gives a uniform bound on $d(o,X_*(h)o)$. This also proves uniform finiteness for changes between two choices of $\gamma_j$ at the same time, whose displacements are bounded by $2R$.

\begin{proposition}\label{contract}
For each sufficiently small $r>0$ there is a continuous assignment $(X,\xi,r)\mapsto[\rho]$ in the chart such that, writing $(X_j,\vv_j)=\Phi_{\gamma_j}([\rho])$, one has
\begin{equation}\label{tracking}
 X_j=X+O(r^2b^{2j}),\qquad
 K_j^{-1}\vv_j=b^jr\ee_1+O(r^3b^{3j})
\end{equation}
up to sign. The assignment is independent of the choices in \eqref{frame}. Its image as $r$ varies contains a non-empty open set, even with $X$ restricted to any smaller open ball about $X_*$.
\end{proposition}

\begin{proof}
Use the coordinates $f_j=X_j-X$, $\uu_j=K_j^{-1}\vv_j$. By \eqref{action}, choosing signs in the linear part by
\[
 K_{j+1}^{-1}X(h_j)^{-1}K_j=a_{-1}=\operatorname{diag}(b,b^{-1}),
\]
the equations take the form
\begin{align*}
 f_{j+1}&=f_j+U_j(f_j,\uu_j),\\
 \uu_{j+1}&=a_{-1}\uu_j+V_j(f_j,\uu_j).
\end{align*}
For each transition we take the sign of the matrix in \eqref{action} giving the displayed linear part. More explicitly, suppressing the arguments $f,\uu$ on the left, we have
\[
 U_j=D_{h_j}(X+f,K_j\uu),\qquad
 V_j=\big(K_{j+1}^{-1}M_{h_j}(X+f,K_j\uu)K_j-a_{-1}\big)\uu .
\]
Here and below norms on finite dimensional coordinate spaces are Euclidean. Uniformly in $j$ we have
\begin{align*}
 |U_j|&\leqslant C|\uu|^2,&
 \|\partial_f U_j\|&\leqslant C|\uu|^2,&
 \|\partial_{\uu} U_j\|&\leqslant C|\uu|,\\
 |V_j|&\leqslant C(|f|+|\uu|^2)|\uu|,&
 \|\partial_f V_j\|&\leqslant C|\uu|,&
 \|\partial_{\uu} V_j\|&\leqslant C(|f|+|\uu|^2).
\end{align*}
Indeed the matrix multiplying $\uu$ is smooth and even in $\uu$ with the displayed linear part at $f=0,\uu=0$. The uniformity follows from compactness of the frames and finiteness of the changes of chart.

Set $\uu_j=b^jr\ee_1+\ww_j$. Solve the equations with the prescribed asymptotics by taking a fixed point of
\begin{equation}\label{series}
 \widehat f_j=-\sum_{l\geqslant j}U_l(f_l,\uu_l),\qquad
 \widehat{\ww}_j=-\sum_{l\geqslant j}a_{-1}^{\,j-l-1}V_l(f_l,\uu_l).
\end{equation}
We give the estimates since the time interval is infinite. Use the norm
\[
 \|(f,\ww)\|=\sup_{j\geqslant0}b^{-2j}|f_j|
                +\sup_{j\geqslant0}b^{-3j}|\ww_j|.
\]
On the closed ball of radius $C_0r^2$ with $C_0$ sufficiently large and $r$ sufficiently small we have $|\uu_j|\leqslant2rb^j$. The first sum is bounded by $C_1r^2 b^{2j}$ independently of the ball constant $C_0$. The second is bounded by
\[
 C_2(C_0)r^3\sum_{l\geqslant j} b^{-(l+1-j)}b^{3l}
 =\frac{C_2(C_0)}{b(1-b^2)}r^3b^{3j}.
\]
Choose $C_0>2C_1$ and decrease $r$ to get a self-map of this closed ball in the Banach space of sequences with finite norm. For two sequences at distance $d$ the differences of their $U_l$ and $V_l$ are bounded respectively by $C_4rd b^{4l}$ and $C_4rd b^{3l}$ by the derivative estimates. Summation gives a Lipschitz constant at most $C_5r$, which is less than $1$ for all sufficiently small $r$. This proves existence and uniqueness in the ball. Subtraction of consecutive equations gives the required orbit, and the sharper bound on the second sum gives \eqref{tracking}.

Conversely, for an orbit satisfying \eqref{tracking} with fixed uniform constants, take the sign of $\uu_j$ for which the first coordinate is positive. Its image under the chosen transition has first coordinate $b^{j+1}r+O(r^3b^{3j})>0$ for small $r$, so the equations hold with these signs. Iterating backwards from time $N$ gives the partial sums in \eqref{series} with terminal terms $f_N$ and $a_{-1}^{j-N}\ww_N$. The former tends to zero and the latter has norm at most $C r^3 b^{2N+j}$ for $N\geqslant j$. Thus the orbit satisfies \eqref{series}. The same contraction estimate gives uniqueness in any fixed enlargement of the ball after decreasing $r$.

To compare another choice $\gamma'_j=\gamma_j d_j$, apply $\Phi_{d_j}$ to the orbit at time $j$. The $d_j$ belong to a finite set. We have $K'_j=X(d_j)^{-1}K_j$, and \eqref{action} changes the base coordinates by $O(r^2b^{2j})$ and the vector by the linear map $X(d_j)^{-1}$ up to $O(r^3b^{3j})$. Since $\Phi_{\gamma'_j}=\Phi_{d_j}\circ\Phi_{\gamma_j}$ and $d_0=1$, the same initial point satisfies \eqref{tracking} for the new choices. The finite set of possible $d_j$ requires only one fixed enlargement of the uniqueness ball, independent of $X,\xi$ and $r$. Decreasing the upper bound on $r$ once proves independence.

For continuity, from any converging sequence of parameters pass to a diagonal subsequence for which the group elements at each fixed time are eventually constant. This is possible by uniform finiteness for bounded times. The limiting choices satisfy the distance bound with $\leqslant R$. By \eqref{tracking} all orbit points remain in a compact subset of the enlarged chart allowing $\vv=0$. Pass also to a subsequence with convergent initial points. For each fixed time the corresponding point motion is eventually fixed, so continuity of that motion gives \eqref{tracking} for the limiting orbit with the same constants. Uniqueness and independence give the same limit for every subsequence. This proves continuity.

Finally let $\vv=rk\ee_1$ in a sector where a sign is fixed. At time zero the map just constructed has the form
\[
 (X,\vv)\longmapsto\big(X+O(|\vv|^2),\vv+O(|\vv|^3)\big).
\]
In a closed Euclidean ball of radius $\eta/4$ centered at $(X_*,\eta\ee_1)$, the error is less than $\eta/8$ for $\eta>0$ sufficiently small. The image contains the concentric ball of radius $\eta/8$. Indeed for each point $y$ of the latter ball apply the Brouwer fixed point theorem to the map taking the parameter to $y$ minus the error at that parameter. This proves the proposition.
\end{proof}

\subsection{Comparison of traces}

\begin{proposition}\label{compare}
Let $[\rho]$ be obtained from $(X,\xi,r)$ in Proposition~\ref{contract}. For every simple closed curve $\alpha$ on $S$ we have
\[
 \inf_D t(D)=|\tr X(\alpha)|.
\]
\end{proposition}
\begin{proof}
Fix $\alpha$, $X$ and $r$. We use the geodesic representative of $\alpha$ for $X$ and keep the marking fixed as $\xi$ varies. First consider directions for which the ray $ka_t o$ crosses lifts of $\alpha$ at arbitrarily large times with angle bounded away from $0$ and $\pi$. Such directions are dense. Indeed choose a closed geodesic intersecting $\alpha$ transversely. The forward endpoints of its lifts are dense in the circle at infinity. To recall the argument, take deck transformations moving $o$ within bounded distance of points tending out any ray. Along a subsequence the inverse images of $o$ converge to a boundary point. The transformations take every other boundary point to the endpoint of the ray in the limit, as follows by writing each isometry as a rotation, a diagonal matrix and a rotation. Of two distinct translates of the chosen forward endpoint, at least one differs from this exceptional point. A ray with such an endpoint is asymptotic, after a time shift, to the corresponding axis. Apply successive powers of the inverse deck transformation to bring the crossings on the axis back to a fixed one. The corresponding segments of the ray converge with their tangent vectors to the segment of the axis about this crossing. Thus the ray has the required crossings.

Let $t_i\to\infty$ be crossing times and let $D_i^-,D_i^+$ be the regions immediately before and after each crossing. Recenter the crossing by $X(\gamma_j)^{-1}$, where $j=\lfloor t_i\rfloor$. The crossing is now within distance $R+1$ of $o$. Only finitely many lifts of this fixed $\alpha$ meet that ball. By passing to a subsequence, assume that the recentered oriented adjacency is fixed, $K_j$ converges to $K$ and $t_i-j$ converges. The recentered crossing points and unit tangent vectors then converge. The angle bound implies that the limiting tangent is transverse and points from the first region to the second.

We spell out the marking convention in this comparison. For a path from $o$ to a point of a region $D$, prepending the loop $\gamma$ gives a path to $X(\gamma)D$. If the motions along the loop and the path have terminal maps $H_\gamma$ and $H$, respectively, the terminal map for the concatenation is $H H_\gamma$. Thus $\alpha_{X(\gamma)D}=H_\gamma^{-1}(\alpha_D)$ and
\begin{equation}\label{cov}
 t_\rho(X(\gamma)D)=t_{\Phi_\gamma([\rho])}(D).
\end{equation}
Here the subscript indicates the representation used in the definition of $t$. Since the regions $X(\gamma_j)^{-1}D_i^\pm$ are fixed along the subsequence, we evaluate two fixed words at $(X_j,\vv_j)$, which tend to the closed representation $X$. Both traces in absolute value tend to $|\tr X(\alpha)|$.

We claim that $t(D_i^-)>t(D_i^+)$ for all sufficiently large $i$ of this subsequence. In the recentered picture \eqref{tracking} gives
\[
 \frac{\vv_j}{rb^j}=K_j\ee_1+O(r^2b^{2j})\longrightarrow K\ee_1
\]
up to sign. The line of the limiting vector is $K\infty$, the forward endpoint of the limiting tangent geodesic since the recentered ray is $K_j a_{t-j}o$. This endpoint lies strictly on the far side of the fixed crossing line.

To apply \eqref{test}, fix the paths and seam for the recentered adjacency once and for all. Let $\delta$ be the path of the point into the incoming region, $H_t$ the corresponding isotopy, $\eta$ the seam from $\delta(1)$ to the chosen boundary and $\ell$ the preferred boundary loop at the end of $\eta$. In $\pi_1(S,q)$ the homotopy $H_t H_1^{-1}$ gives
\[
 [H_1^{-1}(\eta\ell\eta^{-1})]=[\delta\eta\ell\eta^{-1}\delta^{-1}].
\]
Use the base path $c$ for both the peripheral element and this pulled back loop, joining the truncated $c$ to the truncated $H_1^{-1}\eta$ along a small circle about $q$. Let $A_j$ be the positive trace lift of the resulting boundary holonomy at $(X_j,\vv_j)$ for large $j$. The pair of pants along the seam and \eqref{cov} give
\[
 t(D_i^-)=\tr A_j,\qquad t(D_i^+)=|\tr(P_{\vv_j}^{-1}A_j)|.
\]
Changing the joining arc conjugates $A_j$ by a power of $P_{\vv_j}$ and leaves both traces unchanged.

For the fixed joining arc, $A_j$ tends to the positive trace lift $A$ of $X(\delta\eta\ell\eta^{-1}\delta^{-1})$. Since the lift of $c$ ends at $o$ and $\delta\eta$ lifts from $o$ to the crossing line, this line is the axis of $A$, oriented with the incoming region on its right. Take $B\in\SL$ with $BAB^{-1}=\operatorname{diag}(a,a^{-1})$, $a>1$. The axis is now directed upwards, so the incoming region is on the side with positive real part. By transversality $BK\infty$ belongs to $(-\infty,0)$. Writing $(x,y)^{\mathsf T}=BK\ee_1$, we have $xy<0$.

Since $P_{\vv_j}^{-1}A_j$ also tends to $A$, its trace is positive for large $j$. By \eqref{test} the trace difference is exactly $-\det(\vv_j,A_j\vv_j)$. Hence
\[
 \lim_{i\to\infty}
 \frac{t(D_i^+)-t(D_i^-)}{r^2 b^{2j}}
 =-\det(K\ee_1,AK\ee_1)=(a-a^{-1})xy<0,\qquad j=\lfloor t_i\rfloor.
\]
This proves the claim without requiring the constructed representation to belong to $\Omega$.

For any fixed region $D$, the path from $D$ to $D_i^+$ ends with the indicated crossing for large $i$. In fact the ray crosses each line at most once, and a finite path from $D$ to an initial region of the ray meets only finitely many of these lines. Applying Lemma~\ref{path} to this finite path for the original $[\rho]$, we obtain
\[
 t(D)\geqslant t(D_i^-)\longrightarrow|\tr X(\alpha)|.
\]
Thus for each fixed lift $\beta$ of $\alpha$, taking $D$ with $\alpha_D=\beta$ gives $|\tr\rho(\beta)|\geqslant|\tr X(\alpha)|$ for the dense set of directions. By Proposition~\ref{contract} the left hand side is continuous in $\xi$ for this fixed $\beta$. The inequality therefore holds for every direction. We now take the infimum over all the lifts.

For the reverse bound one need not have crossings. Fix a single lift of $\alpha$ to $\Sigma$. Its images under the inverse point motions for $\gamma_j$ are still lifts of $\alpha$. Their absolute traces are the absolute traces of the fixed lift at $\Phi_{\gamma_j}([\rho])$, tending to $|\tr X(\alpha)|$. This proves the proposition.
\end{proof}

\subsection{Proof of Theorem~\ref{main} when \texorpdfstring{$p=1$}{p = 1}}

For any $X\in\Teich(S)$ take $X_*=X$ in Section~\ref{local}. Since every lift of $\alpha$ is of the form $\alpha_D$, Propositions~\ref{contract} and~\ref{compare} give the first assertion of Theorem~\ref{tracemain}. Given any non-empty open subset of $\Teich(S)$, choose $X_*$ in it and restrict $X$ to a smaller ball about $X_*$ contained in this subset. The second assertion then follows from the last assertion of Proposition~\ref{contract}.

Taking the infimum over $\alpha$ in Theorem~\ref{tracemain}, we have on the constructed family
\[
 I([\rho])=2\cosh\frac{\operatorname{sys}(X)}{2},
\]
where $\operatorname{sys}(X)$ is the length of a shortest closed geodesic. By bilipschitz comparison $\operatorname{sys}(X)$ is continuous in $X$. It is positive and can be made arbitrarily small by shortening one pants curve.

Choose infinitely many pairwise disjoint open intervals in $(2,\infty)$ each containing a value of $2\cosh\frac{\operatorname{sys}(X)}{2}$. For each such interval $J$, the set of $X$ for which this value belongs to $J$ is non-empty and open in $\Teich(S)$. Hence by Theorem~\ref{tracemain}, $I^{-1}(J)$ contains a non-empty open subset of $\M_n^s(\Sigma)$ and has positive measure. Since $I$ is a countable infimum of continuous functions and is $\Mod(\Sigma)$-invariant, these inverse images are measurable and $\Mod(\Sigma)$-invariant. This completes the proof of Theorem~\ref{main}.\hfill$\square$
\\

\noindent{\bf Use of artificial intelligence.} The authors used ChatGPT (OpenAI) to assist in exploring possible approaches to the problem, developing and checking the proofs, and preparing the manuscript. The main mathematical tools and techniques used in this paper are drawn from the authors' previous work on length coordinates of decorated representations \cite{Y}, the generalized Milnor--Wood inequality and the deformation of representations \cite{RY}, and totally hyperbolic non-Fuchsian representations \cite{R}. Human verification of the arguments and proofs in this manuscript is still pending. Hence, the authors assume partial responsibility for the contents of the present version. Once the authors have fully understood and verified all the arguments and proofs, they will upload a human-written version intended for human readers.

\end{document}